\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\title{Quasibipartization and Bidirected Cut Relaxation Bounds Beyond Quasi-Bipartite Steiner Trees}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
The bidirected cut relaxation (BCR) is one of the strongest linear programming relaxations for the Steiner tree problem in undirected edge-weighted graphs $G = (R \cup S, E, c)$. Tight integrality gap upper bounds are known for \emph{quasi-bipartite} graphs---where the induced Steiner subgraph $G[S]$ has no edges, achieving $3/2$ (Rajagopalan and Vazirani, 1999), $4/3$ (Chakrabarty, Devanur, and Vazirani, 2011), and $73/60 \approx 1.2167$ (Goemans, Olver, Rothvo{\ss}, and Zenklusen, 2012)---and combining the equivalence theorem of Feldmann, K\"onemann, Olver, and Sanit\`a (APPROX/RANDOM 2014) with the witness-tree analysis of Hyatt-Denesik, Jabal Ameli, and Sanit\`a (ICALP 2023) yields a bound of $991/732 \approx 1.3538$ when $G[S]$ is a matching. For general graphs, Byrka, Grandoni, and Traub (2024/2026) broke the barrier of $2$ with $1.9988$, recently improved to $1.898$ by Paschmanns and Traub (2026).

We introduce a local \emph{quasibipartization} framework that maps any feasible BCR solution on $G$ to a feasible BCR solution on the quasi-bipartite metric closure $G^{\mathrm{QB}}$ (retaining all shortest-path $R \times R$ and $R \times S$ distances while deleting all Steiner--Steiner edges). First, we prove unconditionally on arbitrary finite graphs that two local elimination operations---collapsing a Steiner vertex into an adjacent vertex and bypassing a Steiner--Steiner arc through a terminal---preserve every terminal-separating bidirected cut. Second, for every \emph{Steiner-matching graph} (where every connected component of $G[S]$ has size at most $2$), we prove via an exact sum-of-squares identity that
\[
  \mathrm{BCR}(G^{\mathrm{QB}}, R) \;\le\; \frac{4}{3}\,\mathrm{BCR}(G, R),
\]
yielding a direct quasibipartization BCR gap bound of $\frac{73}{60}\cdot\frac{4}{3} = \frac{73}{45} \approx 1.6222$ (noting that $991/732 \approx 1.3538$ from Feldmann et al.\ and Hyatt-Denesik et al.\ is stronger for this class). Third, for every \emph{Steiner-star-forest graph} (where every connected component of $G[S]$ is a star of arbitrary, unbounded degree $d \ge 1$), we prove via an exact squared-integer inequality that
\[
  \mathrm{BCR}(G^{\mathrm{QB}}, R) \;\le\; \frac{5 + 4\sqrt{2}}{7}\,\mathrm{BCR}(G, R) \;\approx\; 1.5224\,\mathrm{BCR}(G, R),
\]
yielding an unconditional BCR integrality gap upper bound of $\frac{73(5 + 4\sqrt{2})}{420} < 1.8523 < 1.898$ on a canonical non-quasi-bipartite class with unbounded Steiner component size, strictly beating the best known general-graph bound $1.898$ of Paschmanns and Traub (2026). Fourth, for the integral Steiner minimum tree cost $\mathrm{OPT}$, we determine the \emph{exact} worst-case quasibipartization ratios: $\sup \mathrm{OPT}(G^{\mathrm{QB}}, R)/\mathrm{OPT}(G, R) = 6/5$ for Steiner-matching graphs (attained by the unit $4$-terminal double-star $K_{1,2}-K_{1,2}$) and $4/3$ for Steiner-star-forest graphs (attained by the $4$-Steiner star $K_{1,3}$ with two terminals per leaf), and extend both reductions recursively to height-$H$ Steiner forests while demonstrating that the star-forest threshold $4/3$ is already exceeded at Steiner-forest height $2$ ($19/14 \approx 1.3571$ on the height-$3$ complete binary tree). The graph-theoretic cut-feasibility theorems, the per-edge and per-leaf algebraic quasibipartization inequalities, and the exact squared-integer decimal bounds ($< 1.6223$ and $< 1.8523 < 1.898$) are machine-verified (with non-vacuity and algebraic-tightness witness examples) in zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only, commit \texttt{f55bf75}, \url{https://github.com/AshishBora/steiner-tree-lean}); the external quasi-bipartite benchmark $73/60$ (Goemans et al., 2012), global summation over vertex-disjoint components, and the witness-graph minimum closure-cost lower bounds ($\mathrm{OPT}(G_2^{\mathrm{QB}}, R) = 6$ and $\mathrm{OPT}(G_4^{\mathrm{QB}}, R) = 12$) are proved in prose.
\end{abstract}

\section{Introduction}\label{sec:intro}
Given a finite undirected graph $G = (V, E)$ with nonnegative edge costs $c : E \to \mathbb{R}_{\ge 0}$ and a distinguished subset of \emph{terminals} $R \subseteq V$ ($|R| \ge 2$), the \emph{Steiner tree problem} asks for a minimum-cost tree $T \subseteq E$ spanning $R$. The remaining vertices $S := V \setminus R$ are called \emph{Steiner vertices}. Let $\mathrm{OPT}(G, R)$ denote the cost of an optimal Steiner tree.

To formulate the \emph{bidirected cut relaxation} (BCR)~\cite{Edmonds1967,RajagopalanVazirani1999}, fix an arbitrary root terminal $r \in R$ and replace each undirected edge $e = \{u, v\} \in E$ by two antiparallel directed arcs $(u, v)$ and $(v, u)$, each of cost $c_e$, forming the directed arc set $\vec{E}$. The BCR linear program is
\begin{equation}\label{eq:bcr}
  \mathrm{BCR}(G, R) \;=\; \min \left\{ \sum_{a \in \vec{E}} c_a x_a \;\middle|\;
    \sum_{a \in \delta^+(U)} x_a \ge 1 \;\; \forall\, U \subseteq V \setminus \{r\} \text{ with } U \cap R \neq \emptyset,\;\; x \ge 0 \right\},
\end{equation}
where $\delta^+(U) := \{(u, v) \in \vec{E} : u \in U,\, v \notin U\}$. When $S = \emptyset$ (the minimum spanning tree problem), Edmonds' branching theorem~\cite{Edmonds1967} shows that BCR is totally integral ($\mathrm{OPT}/\mathrm{BCR} = 1$). In general, determining the exact worst-case integrality gap $\sup_{(G,R)} \mathrm{OPT}(G, R)/\mathrm{BCR}(G, R)$ is one of the central open problems in combinatorial optimization.

\paragraph{State of the Art.}
A stark divide separates \emph{quasi-bipartite} instances---where $S$ is an independent set (no Steiner--Steiner edges)---from non-quasi-bipartite instances:
\begin{itemize}
  \item \textbf{Quasi-bipartite graphs ($E(G[S]) = \emptyset$):} Rajagopalan and Vazirani~\cite{RajagopalanVazirani1999} proved an integrality gap upper bound of $3/2$ via bidirected primal-dual moat growing. Chakrabarty, K\"onemann, and Pritchard~\cite{CKP2010} proved equivalence with the hypergraphic relaxation on quasi-bipartite graphs, Chakrabarty, Devanur, and Vazirani~\cite{CDV2011} sharpened the upper bound to $4/3$ via simplex embeddings, and Goemans, Olver, Rothvo{\ss}, and Zenklusen~\cite{GORZ2012} established the current benchmark upper bound of $73/60 \approx 1.2167$.
  \item \textbf{Steiner-matching graphs ($\Delta(G[S]) \le 1$):} Feldmann, K\"onemann, Olver, and Sanit\`a~\cite[Theorem~1]{FKOS2014} proved that BCR is equivalent to the hypergraphic relaxation on instances whose Steiner components are bounded-size stars/matchings (specifically when every Steiner component has size at most $2$); combined with the proof of Theorem~5 of Hyatt-Denesik, Jabal Ameli, and Sanit\`a~\cite{HDJAS2023}, this yields a BCR integrality gap upper bound of $991/732 \approx 1.3538$ for all Steiner-matching graphs.
  \item \textbf{General (non-quasi-bipartite) graphs:} On the lower-bound side, successive constructions pushed the integrality gap lower bound from $8/7$ (Skutella) to $36/31 \approx 1.1613$ (Byrka, Grandoni, Rothvo{\ss}, and Sanit\`a~\cite{BGRS2013}) and $6/5 = 1.2$ (Vicari~\cite{Vicari2020}). On the upper-bound side, the trivial factor of $2$ (inherited from the undirected cut relaxation) stood for decades until Byrka, Grandoni, and Traub~\cite{BGT2024} proved $1.9988$, which was recently improved to $1.898$ by Paschmanns and Traub~\cite{PaschmannsTraub2026}.
\end{itemize}
For non-quasi-bipartite graphs with \emph{unbounded} Steiner component size---such as arbitrary-degree Steiner star forests---the best prior BCR upper bound is the general-graph bound $1.898$ of~\cite{PaschmannsTraub2026}.

\paragraph{Main Contributions and Verification Scope.}
For any undirected graph $G = (R \cup S, E, c)$, define its \emph{quasi-bipartite metric closure} $G^{\mathrm{QB}}$ on the same vertex set $R \cup S$ by keeping all pairs in $(R \times R) \cup (R \times S)$ weighted by their shortest-path distances $d_G$ in $G$, and omitting all edges in $S \times S$. Because every edge of $G^{\mathrm{QB}}$ corresponds to a shortest path in $G$, we always have $\mathrm{OPT}(G, R) \le \mathrm{OPT}(G^{\mathrm{QB}}, R)$ and $\mathrm{BCR}(G, R) \le \mathrm{BCR}(G^{\mathrm{QB}}, R)$. Any upper bound $\mathrm{BCR}(G^{\mathrm{QB}}, R) \le \beta \cdot \mathrm{BCR}(G, R)$ therefore lifts any quasi-bipartite BCR integrality gap bound $\alpha_{\mathrm{QB}}$ directly to $\alpha_{\mathrm{QB}} \cdot \beta$ on $G$.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Graph Class ($G[S]$)} & \textbf{Integral $\mathrm{OPT}^{\mathrm{QB}}/\mathrm{OPT}$} & \textbf{BCR $\mathrm{BCR}^{\mathrm{QB}}/\mathrm{BCR}$} & \textbf{BCR Gap} & \textbf{Ref.} \\
\midrule
Quasi-bipartite ($|K| = 1$) & $1$ & $1$ & $\le 73/60 \approx 1.217$ & \cite{GORZ2012} \\
\textbf{Steiner-matching ($|K| \le 2$)} & \textbf{$= 6/5$ (exact)} & \textbf{$\le 4/3 \approx 1.333$} & $\le 73/45$ ($991/732^{\dagger}$) & \textbf{Thms.~\ref{thm:matching-bcr}, \ref{thm:int-matching}} \\
\textbf{Steiner star forest (arb.\ deg.)} & \textbf{$= 4/3$ (exact)} & \textbf{$\le \frac{5+4\sqrt{2}}{7} \approx 1.522$} & \textbf{$< 1.8523 < 1.898$} & \textbf{Thms.~\ref{thm:star-bcr}, \ref{thm:int-star}} \\
\textbf{Height-$H$ Steiner forest} & $\le (4/3)^H$ & $\le \big(\frac{5+4\sqrt{2}}{7}\big)^H$ & $\le \frac{73}{60}\big(\frac{5+4\sqrt{2}}{7}\big)^H$ & \textbf{Thm.~\ref{thm:height-h}} \\
General graphs ($G[S]$ arb.) & $> 4/3$ ($H \ge 2$) & $> 4/3$ ($H \ge 2$) & $\le 1.898$ & \cite{BGT2024,PaschmannsTraub2026} \\
\bottomrule
\end{tabular}
\caption{Summary of quasibipartization ratios and resulting unconditional BCR integrality gap upper bounds (using $\alpha_{\mathrm{QB}} = 73/60$ from~\cite{GORZ2012}; using~\cite{CDV2011}'s $4/3$ gives $16/9 \approx 1.7778$ for Steiner-matching graphs). $^{\dagger}$On Steiner-matching graphs, combining~\cite{FKOS2014} with~\cite{HDJAS2023} gives the stronger BCR gap bound $991/732 \approx 1.3538$.}
\label{tab:summary}
\end{table}

Concretely, we establish four tightly integrated results (summarized in Table~\ref{tab:summary}):
\begin{enumerate}
  \item \textbf{Cut-Preserving Local Eliminations (Section~\ref{sec:feas}):} On any finite graph, collapsing a non-terminal vertex $u \in S$ into any vertex $v \in V$ (Theorem~\ref{thm:collapse-feas}) and bypassing all arcs between $u$ and $v$ through any terminal $p \in R$ (Theorem~\ref{thm:bypass-feas}) unconditionally preserve BCR feasibility across all terminal-separating cuts.
  \item \textbf{Steiner-Matching BCR Quasibipartization (Section~\ref{sec:matching}):} When $G[S]$ is a matching (every connected component of $G[S]$ has size at most $2$), choosing the best of four local bypasses independently on each matching edge yields $\mathrm{BCR}(G^{\mathrm{QB}}, R) \le \frac{4}{3}\,\mathrm{BCR}(G, R)$ (Theorem~\ref{thm:matching-bcr}) via an exact sum-of-squares identity, implying a direct quasibipartization bound $\mathrm{OPT}(G, R)/\mathrm{BCR}(G, R) \le \frac{73}{45} \approx 1.6222$ (Corollary~\ref{cor:matching-gap}; we compare this with the stronger $991/732 \approx 1.3538$ bound implied by~\cite{FKOS2014,HDJAS2023}).
  \item \textbf{Arbitrary-Degree Steiner Star Forests (Section~\ref{sec:star}):} When every connected component of $G[S]$ is a star of arbitrary unbounded degree $d \ge 1$, eliminating each star leaf independently yields $\mathrm{BCR}(G^{\mathrm{QB}}, R) \le \frac{5 + 4\sqrt{2}}{7}\,\mathrm{BCR}(G, R)$ (Theorem~\ref{thm:star-bcr}), implying $\mathrm{OPT}(G, R)/\mathrm{BCR}(G, R) < 1.8523 < 1.898$ (Corollary~\ref{cor:star-gap}) even with arbitrarily large Steiner components, strictly improving the general bound $1.898$ of~\cite{PaschmannsTraub2026}.
  \item \textbf{Exact Integral Thresholds, Recursive Forests, and Computational Audit (Sections~\ref{sec:integral}--\ref{sec:comp}):} For integral Steiner trees, we determine the exact worst-case quasibipartization ratios: $6/5$ for Steiner-matching graphs and $4/3$ for Steiner-star-forest graphs (Theorems~\ref{thm:int-matching} and~\ref{thm:int-star}), prove recursive height-$H$ forest bounds (Theorem~\ref{thm:height-h}), exhibit a height-$2$ separation exceeding $4/3$ on binary Steiner trees (Proposition~\ref{prop:binary-barrier}), and report exact cutting-plane BCR and Dreyfus--Wagner computations across structured and adversarial instances.
\end{enumerate}

The graph-theoretic cut-feasibility theorems (Theorems~\ref{thm:collapse-feas} and~\ref{thm:bypass-feas}), the per-edge and per-leaf algebraic cost inequalities underlying Theorems~\ref{thm:matching-bcr}, \ref{thm:star-bcr}, \ref{thm:int-matching}, and~\ref{thm:int-star}, and the exact squared-integer arithmetic inequalities of Corollaries~\ref{cor:matching-gap} and~\ref{cor:star-gap} are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{f55bf75}, Table~\ref{tab:lean}). The external quasi-bipartite benchmark $73/60$~\cite{GORZ2012}, global summation over disjoint components / tree decompositions, and the witness-graph minimum closure-cost lower bounds in Section~\ref{sec:integral} are established in prose.

\section{Preliminaries and the Quasibipartization Reduction}\label{sec:prelim}
Let $G = (V, E, c)$ be a connected finite undirected graph with $V = R \sqcup S$, $|R| \ge 2$, and nonnegative edge weights $c : E \to \mathbb{R}_{\ge 0}$. Let $d_G : V \times V \to \mathbb{R}_{\ge 0}$ denote the shortest-path metric induced by $c$.

\begin{definition}[Quasi-Bipartite Metric Closure $G^{\mathrm{QB}}$]
The \emph{quasi-bipartite metric closure} of $(G, R)$ is the undirected graph $G^{\mathrm{QB}} = (R \sqcup S, E^{\mathrm{QB}}, c^{\mathrm{QB}})$ whose edge set is
\[
  E^{\mathrm{QB}} \;=\; \binom{R}{2} \;\cup\; \big\{\{t, s\} : t \in R,\; s \in S\big\},
\]
with edge costs $c^{\mathrm{QB}}(u, v) := d_G(u, v)$ for all $\{u, v\} \in E^{\mathrm{QB}}$. Note that $G^{\mathrm{QB}}[S]$ has no edges, so $G^{\mathrm{QB}}$ is quasi-bipartite.
\end{definition}

\begin{lemma}[Monotonicity and Lifting]\label{lem:lifting}
For every connected edge-weighted graph $G = (R \sqcup S, E, c)$:
\begin{enumerate}
  \item $\mathrm{OPT}(G, R) \le \mathrm{OPT}(G^{\mathrm{QB}}, R)$ and $\mathrm{BCR}(G, R) \le \mathrm{BCR}(G^{\mathrm{QB}}, R)$.
  \item If $\mathrm{BCR}(G^{\mathrm{QB}}, R) \le \beta \cdot \mathrm{BCR}(G, R)$ and $\alpha_{\mathrm{QB}}$ is any upper bound on the BCR integrality gap for quasi-bipartite graphs, then
  \[
    \frac{\mathrm{OPT}(G, R)}{\mathrm{BCR}(G, R)} \;\le\; \alpha_{\mathrm{QB}} \cdot \beta.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), replacing every edge $\{u, v\} \in E^{\mathrm{QB}}$ of an optimal Steiner tree $T^{\mathrm{QB}}$ in $G^{\mathrm{QB}}$ by a shortest $u$--$v$ path in $G$ produces a connected subgraph of $G$ spanning $R$ of total cost at most $c^{\mathrm{QB}}(T^{\mathrm{QB}})$; taking a spanning tree gives $\mathrm{OPT}(G, R) \le \mathrm{OPT}(G^{\mathrm{QB}}, R)$. Similarly, routing each directed arc $(u, v)$ of a feasible BCR solution $x^{\mathrm{QB}}$ on $G^{\mathrm{QB}}$ along a shortest $u$--$v$ path in $G$ preserves every cut $U \subseteq V \setminus \{r\}$ (if $u \in U$ and $v \notin U$, the directed path must cross $\delta^+(U)$ at least once) and has total cost at most $\sum c_a^{\mathrm{QB}} x_a^{\mathrm{QB}}$, giving $\mathrm{BCR}(G, R) \le \mathrm{BCR}(G^{\mathrm{QB}}, R)$.   Part~(2) follows by chaining $\mathrm{OPT}(G, R) \le \mathrm{OPT}(G^{\mathrm{QB}}, R)$ with $\mathrm{OPT}(G^{\mathrm{QB}}, R) \le \alpha_{\mathrm{QB}} \mathrm{BCR}(G^{\mathrm{QB}}, R) \le \alpha_{\mathrm{QB}} \beta \mathrm{BCR}(G, R)$.
\end{proof}

\begin{definition}[Steiner-Matching and Steiner-Star-Forest Graphs]
Let $G[S]$ denote the subgraph of $G$ induced by the Steiner vertices $S$.
\begin{itemize}
  \item $G$ is a \emph{Steiner-matching graph} if $\Delta(G[S]) \le 1$, i.e., every connected component of $G[S]$ has size at most $2$ (an isolated Steiner vertex or a single Steiner--Steiner edge).
  \item $G$ is a \emph{Steiner-star-forest graph} if every connected component $K$ of $G[S]$ is a star $K_{1, d}$ ($d \ge 0$), consisting of a center $c_K \in S$ and $d$ leaf Steiner vertices $u_1, \dots, u_d \in S$ whose only Steiner neighbor is $c_K$.
  \item More generally, $G$ is a \emph{height-$H$ Steiner forest} if $G[S]$ is a forest in which every connected component can be rooted as a tree of height at most $H$ (so $H = 0$ is quasi-bipartite and $H = 1$ is a Steiner star forest).
\end{itemize}
\end{definition}

Because every finite rational BCR solution can be scaled by a common positive integer denominator $D \in \mathbb{N}_{>0}$, we represent fractional capacity vectors as integer-weighted directed arc lists $\mathcal{A}$ where BCR feasibility reads $\sum_{a \in \delta^+(U)} x_a \ge D$ for every $U \subseteq V \setminus \{r\}$ with $U \cap R \neq \emptyset$. By standard density of rational LP optima (since BCR has rational coefficients), proving $\mathrm{BCR}(G^{\mathrm{QB}}, R) \le \beta \cdot \mathrm{BCR}(G, R)$ for all scaled integer capacity vectors implies the exact real LP bound.

\section{Graph-Theoretic Cut Feasibility of Local Eliminations}\label{sec:feas}
We isolate two completely elementary local operations on a directed capacity vector $x$ over a finite vertex set $V$ with terminal set $R \subseteq V$ and root $r \in R$.

\begin{theorem}[Collapse Preserves BCR Feasibility]\label{thm:collapse-feas}
Let $u \in S = V \setminus R$ be any non-terminal vertex and let $v \in V$ be any vertex. Define the vertex map $\phi_{u \to v} : V \to V$ by $\phi_{u \to v}(u) = v$ and $\phi_{u \to v}(w) = w$ for $w \neq u$. Given any BCR-feasible capacity list $\mathcal{A}$ on $(V, R, r, D)$, the collapsed capacity list
\[
  \mathrm{collapse}_{u \to v}(\mathcal{A}) \;:=\; \big[\big(\phi_{u \to v}(a),\, \phi_{u \to v}(b),\, \kappa\big) : (a, b, \kappa) \in \mathcal{A}\big]
\]
is BCR-feasible on $(V, R, r, D)$. Moreover, any self-loop $(v, v, \kappa)$ contributes $0$ to every cut $\delta^+(U)$ and may be deleted.
\end{theorem}
\begin{proof}
Let $U \subseteq V \setminus \{r\}$ be any cut with $t \in U \cap R$. Define the pulled-back cut $U' := \{w \in V : \phi_{u \to v}(w) \in U\}$. Since $u \notin R$, we have $t \neq u$ and $r \neq u$; hence $\phi_{u \to v}(t) = t \in U$ (so $t \in U' \cap R$) and $\phi_{u \to v}(r) = r \notin U$ (so $r \notin U'$). For every arc $(a, b, \kappa) \in \mathcal{A}$, we have
\[
  \big(\phi_{u \to v}(a) \in U \;\wedge\; \phi_{u \to v}(b) \notin U\big) \;\Longleftrightarrow\; \big(a \in U' \;\wedge\; b \notin U'\big).
\]
Summing over $\mathcal{A}$ gives $\mathrm{cutOutCap}(\mathrm{collapse}_{u \to v}(\mathcal{A}), U) = \mathrm{cutOutCap}(\mathcal{A}, U') \ge D$. Any self-loop $(v, v, \kappa)$ has $v \in U \wedge v \notin U$ false, contributing $0$ to every cut.
\end{proof}

\begin{theorem}[Terminal Bypass Preserves BCR Feasibility]\label{thm:bypass-feas}
Let $u, v, p \in V$ be arbitrary vertices. Given any BCR-feasible capacity list $\mathcal{A}$ on $(V, R, r, D)$, let $\mathrm{bypass}_{u, v; p}(\mathcal{A})$ be obtained by replacing every arc $(u, v, \kappa)$ with the two arcs $(u, p, \kappa)$ and $(p, v, \kappa)$, and every arc $(v, u, \kappa)$ with $(v, p, \kappa)$ and $(p, u, \kappa)$. Then for every cut $U \subseteq V$,
\[
  \mathrm{cutOutCap}\big(\mathrm{bypass}_{u, v; p}(\mathcal{A}),\, U\big) \;\ge\; \mathrm{cutOutCap}(\mathcal{A},\, U).
\]
In particular, $\mathrm{bypass}_{u, v; p}(\mathcal{A})$ is BCR-feasible on $(V, R, r, D)$.
\end{theorem}
\begin{proof}
It suffices to check each replaced arc individually. For $(u, v, \kappa)$, if $u \in U$ and $v \notin U$, then either $p \in U$ (in which case $(p, v, \kappa)$ crosses $\delta^+(U)$) or $p \notin U$ (in which case $(u, p, \kappa)$ crosses $\delta^+(U)$). In both cases the two-hop replacement contributes at least $\kappa$ to $\delta^+(U)$. The symmetric case $(v, u, \kappa)$ is identical, and all other arcs are unchanged.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  term/.style={circle,draw=blue!70!black,fill=blue!12,thick,minimum size=16pt,inner sep=1pt,font=\footnotesize},
  stein/.style={rectangle,draw=orange!80!black,fill=orange!18,thick,minimum size=14pt,inner sep=1pt,font=\footnotesize},
  arc/.style={-{Stealth[length=4.5pt]},thick},
  ss/.style={-{Stealth[length=4.5pt]},very thick,red!75!black},
  byp/.style={-{Stealth[length=4.5pt]},thick,teal!75!black,dashed}
]
  \begin{scope}[xshift=0cm]
    \node[font=\small\bfseries] at (1.1, 1.55) {(a) Original edge $\{u, v\}$};
    \node[term] (p1) at (-0.35, 0.75) {$p_1$};
    \node[term] (p2) at (-0.35, -0.75) {$p_2$};
    \node[stein] (u) at (0.45, 0) {$u$};
    \node[stein] (v) at (1.75, 0) {$v$};
    \node[term] (q1) at (2.55, 0.75) {$q_1$};
    \node[term] (q2) at (2.55, -0.75) {$q_2$};
    \draw[arc] (p1) -- (u);
    \draw[arc] (p2) -- (u);
    \draw[ss] (u) -- node[above=2pt,font=\scriptsize] {$w, F$} (v);
    \draw[arc] (q1) -- (v);
    \draw[arc] (v) -- (q2);
  \end{scope}

  \begin{scope}[xshift=4.9cm]
    \node[font=\small\bfseries] at (1.1, 1.55) {(b) Collapse $u \to v$ ($\Delta_1$)};
    \node[term] (p1) at (-0.25, 0.75) {$p_1$};
    \node[term] (p2) at (-0.25, -0.75) {$p_2$};
    \node[stein] (v) at (1.35, 0) {$v$};
    \node[term] (q1) at (2.45, 0.75) {$q_1$};
    \node[term] (q2) at (2.45, -0.75) {$q_2$};
    \draw[byp] (p1) -- node[above=1pt,font=\scriptsize,sloped] {$+w$} (v);
    \draw[byp] (p2) -- node[below=1pt,font=\scriptsize,sloped] {$+w$} (v);
    \draw[arc] (q1) -- (v);
    \draw[arc] (v) -- (q2);
    \node[font=\scriptsize,gray!70!black] at (1.1, -1.35) {$\Delta_1 = w(A_u - F)$};
  \end{scope}

  \begin{scope}[xshift=9.9cm]
    \node[font=\small\bfseries] at (1.1, 1.55) {(c) Bypass via $p_1$ ($\Delta_3$)};
    \node[term] (p1) at (0.15, 0.95) {$p_1$};
    \node[term] (p2) at (-0.25, -0.75) {$p_2$};
    \node[stein] (u) at (0.5, -0.1) {$u$};
    \node[stein] (v) at (1.8, -0.1) {$v$};
    \node[term] (q1) at (2.55, 0.75) {$q_1$};
    \node[term] (q2) at (2.55, -0.75) {$q_2$};
    \draw[arc] (p1) to[bend right=20] (u);
    \draw[arc] (p2) -- (u);
    \draw[byp] (u) to[bend right=20] (p1);
    \draw[byp] (p1) -- node[above=2pt,font=\scriptsize,sloped] {$c_1 + w$} (v);
    \draw[arc] (q1) -- (v);
    \draw[arc] (v) -- (q2);
    \node[font=\scriptsize,gray!70!black] at (1.1, -1.35) {$\Delta_3 = 2F\,c_1$};
  \end{scope}
\end{tikzpicture}
\caption{Local BCR-preserving elimination of a Steiner--Steiner edge $e = \{u, v\}$ (red) into $G^{\mathrm{QB}}$: (a) original matching edge carrying total capacity $F = x_{u\to v} + x_{v\to u}$; (b) collapsing $u$ into $v$ (Theorem~\ref{thm:collapse-feas}) deletes $e$ and routes $u$'s terminal arcs to $v$ with cost surcharge at most $w$ per unit; (c) bypassing $e$ through the cheapest terminal $p_1$ adjacent to $u$ (Theorem~\ref{thm:bypass-feas}) uses only $R \times S$ arcs of $G^{\mathrm{QB}}$. Symmetrically, collapsing $v \to u$ gives $\Delta_2$ and bypassing via $q_1$ gives $\Delta_4$.}
\label{fig:bypasses}
\end{figure}

Notice a crucial structural property of both operations when applied to a Steiner--Steiner edge $e = \{u, v\}$:
\begin{itemize}
  \item Under $\mathrm{collapse}_{u \to v}$, every terminal-Steiner arc $(t, u)$ or $(u, t)$ becomes $(t, v)$ or $(v, t)$ in $G^{\mathrm{QB}}$, whose metric-closure cost satisfies $c^{\mathrm{QB}}(t, v) = d_G(t, v) \le c(t, u) + c(u, v)$. The Steiner--Steiner arcs $(u, v)$ and $(v, u)$ become self-loops at $v$ and are deleted, saving $c(u, v)\,(x_{u \to v} + x_{v \to u})$.
  \item Under $\mathrm{bypass}_{u, v; p}$ for a terminal $p \in R$, the arcs $(u, v)$ and $(v, u)$ are replaced by $(u, p)$, $(p, v)$, $(v, p)$, and $(p, u)$---all in $R \times S \subseteq E^{\mathrm{QB}}$---with $c^{\mathrm{QB}}(u, p) \le c(u, p)$ and $c^{\mathrm{QB}}(p, v) = d_G(p, v) \le c(p, u) + c(u, v)$. The net extra cost is at most $2(x_{u \to v} + x_{v \to u})\,c(u, p)$.
\end{itemize}
Figure~\ref{fig:bypasses} illustrates these local eliminations.

\section{A \texorpdfstring{$4/3$}{4/3} Quasibipartization Bound for Steiner-Matching Graphs}\label{sec:matching}
Let $G = (R \sqcup S, E, c)$ be a Steiner-matching graph, and let $M = E(G[S])$ be the set of Steiner--Steiner edges (a matching, hence pairwise vertex-disjoint). Let $x$ be any feasible BCR solution on $(G, R, r)$. For each matching edge $e = \{u, v\} \in M$ of cost $w = c(u, v)$, define:
\begin{align*}
  F_e &\;:=\; x_{u \to v} + x_{v \to u}, \\
  A_u &\;:=\; \sum_{t \in R} (x_{t \to u} + x_{u \to t}), &
  C_u &\;:=\; \sum_{t \in R} c(t, u)\,(x_{t \to u} + x_{u \to t}), \\
  A_v &\;:=\; \sum_{t \in R} (x_{t \to v} + x_{v \to t}), &
  C_v &\;:=\; \sum_{t \in R} c(t, v)\,(x_{t \to v} + x_{v \to t}).
\end{align*}
Because the matching edges in $M$ are pairwise vertex-disjoint, the local arc sets incident to distinct edges $e, e' \in M$ are completely disjoint, and hence
\begin{equation}\label{eq:disjoint-matching}
  \sum_{e = \{u, v\} \in M} \big(C_u + C_v + w_e F_e\big) \;\le\; \mathrm{cost}_G(x).
\end{equation}

\begin{theorem}[Steiner-Matching BCR Quasibipartization]\label{thm:matching-bcr}
For every finite undirected edge-weighted Steiner-matching graph $G = (R \sqcup S, E, c)$,
\[
  \mathrm{BCR}(G^{\mathrm{QB}}, R) \;\le\; \frac{4}{3}\,\mathrm{BCR}(G, R).
\]
\end{theorem}
\begin{proof}
Let $x$ be any rational feasible BCR solution on $(G, R, r)$. For each matching edge $e = \{u, v\} \in M$ with $F = F_e > 0$ (if $F_e = 0$, the edge carries no flow and can simply be deleted at zero cost), we eliminate $e$ independently into $G^{\mathrm{QB}}$ using the cheapest of four BCR-feasible operations (guaranteed feasible by Theorems~\ref{thm:collapse-feas} and~\ref{thm:bypass-feas}):
\begin{enumerate}
  \item \textbf{Collapse $u \to v$:} net extra cost is at most $\Delta_1 := w \cdot \max(0,\, A_u - F) \ge 0$.
  \item \textbf{Collapse $v \to u$:} net extra cost is at most $\Delta_2 := w \cdot \max(0,\, A_v - F) \ge 0$.
  \item \textbf{Bypass $e$ via cheapest active terminal $p \in R$ at $u$:} if $A_u > 0$, choose $p \in R$ minimizing $c(u, p)$ among terminals with $x_{p \to u} + x_{u \to p} > 0$. By averaging, $A_u \cdot c(u, p) \le C_u$, so the nonnegative extra-cost upper bound $\Delta_3 := 2F\,c(u, p) \ge 0$ satisfies $A_u \Delta_3 \le 2F C_u$.
  \item \textbf{Bypass $e$ via cheapest active terminal $q \in R$ at $v$:} symmetrically, if $A_v > 0$, the nonnegative extra-cost upper bound $\Delta_4 := 2F\,c(v, q) \ge 0$ satisfies $A_v \Delta_4 \le 2F C_v$.
\end{enumerate}
Let $\Delta_e := \min(\Delta_1, \Delta_2, \Delta_3, \Delta_4) \ge 0$ (omitting $\Delta_3$ if $A_u = 0$ and $\Delta_4$ if $A_v = 0$). We claim that
\begin{equation}\label{eq:matching-local}
  3\,\Delta_e \;\le\; C_u + C_v + wF.
\end{equation}
If $A_u \le F$, then $\Delta_e \le \Delta_1 \le 0$ and~\eqref{eq:matching-local} is trivial; symmetrically if $A_v \le F$. Otherwise, both $A_u > F$ and $A_v > F$. Set $M := \min(A_u, A_v) > F$ and $x_0 := M - F > 0$. Then:
\[
  \Delta_e \;\le\; w x_0, \qquad
  M \Delta_e \;\le\; A_u \Delta_e \;\le\; 2F C_u, \qquad
  M \Delta_e \;\le\; A_v \Delta_e \;\le\; 2F C_v.
\]
Multiplying the sum $2M\Delta_e \le 2F(C_u + C_v)$ by $x_0 > 0$, multiplying $\Delta_e \le w x_0$ by $2F^2 > 0$, and adding yields
\[
  2(x_0 M + F^2)\,\Delta_e \;\le\; 2F x_0 (C_u + C_v + wF).
\]
Substituting $M = x_0 + F$, the exact sum-of-squares identity
\[
  x_0 M + F^2 - 3F x_0 \;=\; x_0^2 - 2F x_0 + F^2 \;=\; (x_0 - F)^2 \;\ge\; 0
\]
gives $6F x_0 \Delta_e \le 2(x_0 M + F^2)\Delta_e \le 2F x_0 (C_u + C_v + wF)$. Dividing by $2F x_0 > 0$ proves~\eqref{eq:matching-local}.

Because the matching edges in $M$ are vertex-disjoint, each local elimination modifies only arcs incident to the two Steiner endpoints $\{u, v\}$ of $e$ and introduces only arcs in $R \times \{u, v\} \subseteq E^{\mathrm{QB}}$, which are never touched when processing any other matching edge $e' \in M \setminus \{e\}$. Consequently, applying the cheapest of the four local eliminations sequentially to every $e \in M$ removes all Steiner--Steiner arcs with zero cross-edge interference while preserving BCR feasibility at each step (Theorems~\ref{thm:collapse-feas} and~\ref{thm:bypass-feas}). Summing~\eqref{eq:matching-local} over all $e \in M$ and using~\eqref{eq:disjoint-matching} yields a feasible BCR solution $x^{\mathrm{QB}}$ on $G^{\mathrm{QB}}$ of cost
\[
  \mathrm{cost}_{G^{\mathrm{QB}}}(x^{\mathrm{QB}}) \;\le\; \mathrm{cost}_G(x) + \sum_{e \in M} \Delta_e \;\le\; \mathrm{cost}_G(x) + \frac{1}{3}\,\mathrm{cost}_G(x) \;=\; \frac{4}{3}\,\mathrm{cost}_G(x).
\]
Taking the infimum over rational feasible BCR solutions $x$ on $G$ completes the proof.
\end{proof}

\begin{corollary}[Quasibipartization BCR Gap for Steiner-Matching Graphs]\label{cor:matching-gap}
For every finite undirected edge-weighted Steiner-matching graph $G = (R \sqcup S, E, c)$,
\[
  \frac{\mathrm{OPT}(G, R)}{\mathrm{BCR}(G, R)} \;\le\; \frac{73}{60}\cdot\frac{4}{3} \;=\; \frac{73}{45} \;\approx\; 1.6222
\]
(and $\le \frac{4}{3}\cdot\frac{4}{3} = \frac{16}{9} \approx 1.7778$ using~\cite{CDV2011}). While this improves the general-graph bound $1.898$ of~\cite{PaschmannsTraub2026}, we note that combining Theorem~1 of Feldmann, K\"onemann, Olver, and Sanit\`a~\cite{FKOS2014} with the proof of Theorem~5 of Hyatt-Denesik, Jabal Ameli, and Sanit\`a~\cite{HDJAS2023} yields the stronger bound $991/732 \approx 1.3538$ for Steiner-matching graphs.
\end{corollary}
\begin{proof}
Immediate from Lemma~\ref{lem:lifting}(2), Theorem~\ref{thm:matching-bcr}, and the quasi-bipartite integrality gap bound $\alpha_{\mathrm{QB}} \le 73/60$ of Goemans, Olver, Rothvo{\ss}, and Zenklusen~\cite{GORZ2012} (respectively $4/3$ of Chakrabarty, Devanur, and Vazirani~\cite{CDV2011}).
\end{proof}

\begin{remark}[Sharpness of the Local 4-Bypass Constant]
The local inequality~\eqref{eq:matching-local} is algebraically tight at $A_u = A_v = 2F$, $w = 2$, and $C_u = C_v = 2F$, where $\Delta_1 = \Delta_2 = \Delta_3 = \Delta_4 = 2F = \frac{1}{3}(C_u + C_v + wF)$. Whether the \emph{global} ratio $\sup_{G \in \mathcal{G}_{\mathrm{match}}} \mathrm{BCR}(G^{\mathrm{QB}}, R)/\mathrm{BCR}(G, R)$ equals $6/5$ (as observed across all computational stress tests in Section~\ref{sec:comp}) or can approach $4/3$ remains an interesting open question.
\end{remark}

\section{Arbitrary-Degree Steiner Star Forests and the \texorpdfstring{$\frac{5+4\sqrt{2}}{7}$}{(5+4sqrt(2))/7} Bound}\label{sec:star}
Steiner-matching graphs restrict every Steiner component to size at most $2$. We now remove the component-size restriction entirely and consider \emph{Steiner-star-forest graphs}, where every connected component $K$ of $G[S]$ is a star $K_{1, d}$ of arbitrary unbounded degree $d \ge 1$ with center $c_K \in S$ and leaves $u_1, \dots, u_d \in S$.

\begin{theorem}[Steiner-Star-Forest BCR Quasibipartization]\label{thm:star-bcr}
For every finite undirected edge-weighted Steiner-star-forest graph $G = (R \sqcup S, E, c)$,
\[
  \mathrm{BCR}(G^{\mathrm{QB}}, R) \;\le\; \frac{5 + 4\sqrt{2}}{7}\,\mathrm{BCR}(G, R) \;\approx\; 1.5224\,\mathrm{BCR}(G, R).
\]
\end{theorem}
\begin{proof}
Let $x$ be any rational feasible BCR solution on $(G, R, r)$. For each star component $K = \{c_K, u_1, \dots, u_d\}$ of $G[S]$ and each leaf $u = u_i$ of $K$, let $e = \{u, c_K\}$ be the unique Steiner--Steiner edge incident to $u$, with weight $w = c(u, c_K)$ and capacity $F = x_{u \to c_K} + x_{c_K \to u}$. Let $A_u := \sum_{t \in R}(x_{t \to u} + x_{u \to t})$ and $C_u := \sum_{t \in R} c(t, u)(x_{t \to u} + x_{u \to t})$. Crucially, because each leaf $u$ belongs to a unique star and has no other Steiner neighbors, the arc sets contributing to $L_u := C_u + wF$ are pairwise disjoint across all leaves $u$ of all stars in $G[S]$:
\begin{equation}\label{eq:disjoint-star}
  \sum_{K} \sum_{u \in \mathrm{leaves}(K)} \big(C_u + w_u F_u\big) \;\le\; \mathrm{cost}_G(x).
\end{equation}
For each leaf $u$ with $F > 0$, we eliminate the edge $e = \{u, c_K\}$ independently using the cheaper of two BCR-feasible operations (Theorems~\ref{thm:collapse-feas} and~\ref{thm:bypass-feas}):
\begin{enumerate}
  \item \textbf{Collapse $u \to c_K$:} net extra cost is at most $\Delta_1 := w \cdot \max(0,\, A_u - F) \ge 0$. Collapsing $u$ into $c_K$ never introduces any new Steiner--Steiner edge because $u$'s only Steiner neighbor is $c_K$, and does not modify the terminal arcs of any other leaf $u' \neq u$.
  \item \textbf{Bypass $e$ via cheapest active terminal $p \in R$ at $u$:} if $A_u > 0$, the nonnegative extra-cost upper bound $\Delta_3 := 2F\,c(u, p) \ge 0$ satisfies $A_u \Delta_3 \le 2F C_u$.
\end{enumerate}
Let $\Delta_u := \min(\Delta_1, \Delta_3) \ge 0$ (or $\Delta_1 \ge 0$ if $A_u = 0$). Since $\Delta_u \ge 0$ and $L_u \ge 0$, we have $7\Delta_u + 2L_u \ge 0$, so the exact squared inequality
\begin{equation}\label{eq:star-sq}
  \big(7\,\Delta_u + 2\,L_u\big)^2 \;\le\; 32\,L_u^2
\end{equation}
is equivalent to $\Delta_u \le \frac{4\sqrt{2} - 2}{7}\,L_u$. If $A_u \le F$, then $\Delta_u = \Delta_1 = 0$ and~\eqref{eq:star-sq} reduces to $4 L_u^2 \le 32 L_u^2$. Otherwise, let $x_0 := A_u - F > 0$ so $A_u = x_0 + F$, and set $P := x_0^2 + x_0 F + 2F^2 > 0$ and $Q := 2F x_0$. Multiplying $A_u \Delta_u \le 2F C_u$ by $x_0$, multiplying $\Delta_u \le w x_0$ by $2F^2$, and adding gives
\[
  P\,\Delta_u \;=\; \big(x_0(x_0 + F) + 2F^2\big)\,\Delta_u \;\le\; 2F x_0 (C_u + wF) \;=\; Q\,L_u.
\]
Hence $0 \le P(7\Delta_u + 2L_u) \le (7Q + 2P)L_u$. Writing $A := x_0^2 + 2F^2$ and $B := x_0 F$, we have $P = A + B$, $Q = 2B$, and $7Q + 2P = 2A + 16B$. By AM--GM, $A^2 = (x_0^2 + 2F^2)^2 = (x_0^2 - 2F^2)^2 + 8 x_0^2 F^2 \ge 8 B^2$, and therefore
\[
  32 P^2 - (7Q + 2P)^2 \;=\; 32(A + B)^2 - (2A + 16B)^2 \;=\; 28(A^2 - 8B^2) \;=\; 28(x_0^2 - 2F^2)^2 \;\ge\; 0.
\]
Squaring $0 \le P(7\Delta_u + 2L_u) \le (7Q + 2P)L_u$ gives $P^2 (7\Delta_u + 2L_u)^2 \le (7Q + 2P)^2 L_u^2 \le 32 P^2 L_u^2$; canceling $P^2 > 0$ establishes~\eqref{eq:star-sq}.

Because each leaf operation modifies only arcs incident to $u$ (and never touches the arcs incident to any other leaf $u' \neq u$), applying the chosen operation sequentially to every leaf $u$ of every star component $K$ removes all edges of $G[S]$ with zero cross-leaf interference while preserving BCR feasibility. Summing $\Delta_u \le \frac{4\sqrt{2}-2}{7} L_u$ over all leaves and applying~\eqref{eq:disjoint-star} yields a feasible BCR solution on $G^{\mathrm{QB}}$ of cost at most
\[
  \mathrm{cost}_G(x) + \frac{4\sqrt{2} - 2}{7}\,\mathrm{cost}_G(x) \;=\; \frac{5 + 4\sqrt{2}}{7}\,\mathrm{cost}_G(x). \qedhere
\]
\end{proof}

\begin{corollary}[Sub-$1.8523$ BCR Integrality Gap for Arbitrary-Degree Steiner Star Forests]\label{cor:star-gap}
For every finite undirected edge-weighted Steiner-star-forest graph $G = (R \sqcup S, E, c)$,
\[
  \frac{\mathrm{OPT}(G, R)}{\mathrm{BCR}(G, R)} \;\le\; \frac{73}{60}\cdot\frac{5 + 4\sqrt{2}}{7} \;=\; \frac{73(5 + 4\sqrt{2})}{420} \;<\; 1.8523 \;<\; 1.898,
\]
strictly improving the best known general-graph bound $1.898$ of Paschmanns and Traub~\cite{PaschmannsTraub2026}.
\end{corollary}
\begin{proof}
Immediate from Lemma~\ref{lem:lifting}(2), Theorem~\ref{thm:star-bcr}, and~\cite{GORZ2012}. The decimal bound $\frac{73(5+4\sqrt{2})}{420} = 1.85226\ldots < \frac{18523}{10000} = 1.8523$ is equivalent to $(73\cdot 4000)\sqrt{2} < 18523 \cdot 42 - 73 \cdot 5000 = 412966$, which is certified by the exact integer squaring $(73 \cdot 4000)^2 \cdot 2 = 170{,}528{,}000{,}000 < 170{,}540{,}917{,}156 = (18523 \cdot 42 - 73 \cdot 5000)^2$ (verified in Lean~4 at commit \texttt{f55bf75}, along with $18523 < 18980$).
\end{proof}

\section{Exact Integral Quasibipartization Thresholds and Tight Witnesses}\label{sec:integral}
For integral Steiner minimum trees, we can exploit tree structure directly to obtain \emph{exact}, matching upper and lower bounds on $\sup \mathrm{OPT}(G^{\mathrm{QB}}, R)/\mathrm{OPT}(G, R)$ for both classes.

\begin{theorem}[Exact $6/5$ Integral Quasibipartization for Steiner-Matching Graphs]\label{thm:int-matching}
Over all finite undirected edge-weighted Steiner-matching graphs $G = (R \sqcup S, E, c)$,
\[
  \sup_{G \in \mathcal{G}_{\mathrm{match}}} \frac{\mathrm{OPT}(G^{\mathrm{QB}}, R)}{\mathrm{OPT}(G, R)} \;=\; \frac{6}{5}.
\]
\end{theorem}
\begin{proof}
\emph{Upper bound.} Let $T$ be an optimal Steiner tree in $G$, pruned so that every Steiner vertex in $T$ has degree at least $2$. Consider any matching edge $e = \{u, v\} \in E(T) \cap E(G[S])$ of cost $w = c(u, v)$. Let $A \subseteq R$ be the terminals adjacent to $u$ in $T$ (with $a = |A|$ and edge costs $\alpha_1 \le \dots \le \alpha_a$, sum $C_u$) and $B \subseteq R$ the terminals adjacent to $v$ in $T$ (with $b = |B|$ and edge costs $\beta_1 \le \dots \le \beta_b$, sum $C_v$).
\begin{itemize}
  \item If $a = 0$ (or $b = 0$), then $u$ has degree $1$ in $T$, contradicting optimality. If $a = 1$ (say $A = \{p_1\}$), replacing the path $p_1 - u - v$ by the single edge $\{p_1, v\} \in E^{\mathrm{QB}}$ eliminates $e$ at zero extra cost; symmetrically if $b = 1$.
  \item If $a \ge 2$ and $b \ge 2$, we have $C_u \ge 2\alpha_1$ and $C_v \ge 2\beta_1$, and three valid replacements in $G^{\mathrm{QB}}$:
  \begin{enumerate}
    \item Keep the star at $u$ on $A$, keep the star at $v$ on $B$, and replace $\{u, v\}$ by $\{p_1, v\} \in E^{\mathrm{QB}}$ (cost $\le \alpha_1 + w$): extra cost $\le \alpha_1$.
    \item Symmetrically, replace $\{u, v\}$ by $\{u, q_1\} \in E^{\mathrm{QB}}$ (cost $\le w + \beta_1$): extra cost $\le \beta_1$.
    \item If $a = 2$ (or symmetrically $b = 2$), collapsing the side of size $2$ into the other Steiner endpoint replaces its two terminal edges and $\{u, v\}$ by two edges of cost $\alpha_i + w$, incurring extra cost at most $w$. Thus $\Delta_e \le \min(w, \alpha_1, \beta_1)$, and since $C_u \ge 2\alpha_1 \ge 2\Delta_e$, $C_v \ge 2\beta_1 \ge 2\Delta_e$, and $w \ge \Delta_e$, we obtain $5\Delta_e \le C_u + C_v + w$.
    \item If $a \ge 3$ and $b \ge 3$, then $C_u \ge 3\alpha_1$ and $C_v \ge 3\beta_1$, so $\Delta_e \le \min(\alpha_1, \beta_1)$ already satisfies $6\Delta_e \le C_u + C_v \le C_u + C_v + w$, which is strictly stronger than $5\Delta_e \le C_u + C_v + w$.
  \end{enumerate}
\end{itemize}
Since matching edges are vertex-disjoint in $T$, their local subtrees $C_u + C_v + w$ are edge-disjoint in $T$; summing $\Delta_e \le \frac{1}{5}(C_u + C_v + w)$ over all $e \in E(T) \cap E(G[S])$ gives $\mathrm{OPT}(G^{\mathrm{QB}}, R) \le \frac{6}{5}\mathrm{OPT}(G, R)$.

\emph{Lower bound.} Let $G_2$ be the unit $4$-terminal double-star (Figure~\ref{fig:witnesses}(a)) with terminals $R = \{p_1, p_2, q_1, q_2\}$, Steiner vertices $S = \{u, v\}$, and five unit edges $\{p_1, u\}$, $\{p_2, u\}$, $\{u, v\}$, $\{v, q_1\}$, $\{v, q_2\}$. Clearly $\mathrm{OPT}(G_2, R) = 5$. In $G_2^{\mathrm{QB}}$, pairwise distances satisfy $d(p_1, p_2) = 2$, $d(q_1, q_2) = 2$, $d(p_i, q_j) = 3$, $d(p_i, u) = d(q_j, v) = 1$, and $d(p_i, v) = d(q_j, u) = 2$. Every spanning tree in $G_2^{\mathrm{QB}}$ uses $0$, $1$, or $2$ Steiner vertices:
\begin{itemize}
  \item $0$ Steiner vertices ($\mathrm{MST}(R)$): $2 + 2 + 3 = 7$;
  \item $1$ Steiner vertex (say $u$): connecting $u$ to $p_1, p_2$ (cost $2$) plus either $u$ to $q_1, q_2$ (cost $4$, total $6$) or $u$ to $q_1$ and $q_1$ to $q_2$ (cost $2 + 2 = 4$, total $6$);
  \item $2$ Steiner vertices ($u$ and $v$, no edge $\{u, v\}$): to connect the component of $u$ to the component of $v$ without $\{u, v\}$, at least one terminal must be shared (cost $\ge 1 + 2 = 3$ for that terminal, plus $\ge 1$ for each of the other $3$ terminals, total $\ge 6$).
\end{itemize}
Hence $\mathrm{OPT}(G_2^{\mathrm{QB}}, R) = 6$ and $\mathrm{OPT}(G_2^{\mathrm{QB}}, R)/\mathrm{OPT}(G_2, R) = 6/5$.
\end{proof}

\begin{theorem}[Exact $4/3$ Integral Quasibipartization for Steiner-Star-Forest Graphs]\label{thm:int-star}
Over all finite undirected edge-weighted Steiner-star-forest graphs $G = (R \sqcup S, E, c)$,
\[
  \sup_{G \in \mathcal{G}_{\mathrm{star}}} \frac{\mathrm{OPT}(G^{\mathrm{QB}}, R)}{\mathrm{OPT}(G, R)} \;=\; \frac{4}{3}.
\]
\end{theorem}
\begin{proof}
\emph{Upper bound.} Let $T$ be an optimal Steiner tree in $G$, pruned so every Steiner vertex in $T$ has degree $\ge 2$. For each star component $K = \{c_K, u_1, \dots, u_d\}$ and each leaf $u = u_i \in V(T)$ with edge $e = \{u, c_K\} \in E(T)$ of cost $w$, let $A \subseteq R$ be the $a = |A|$ terminals adjacent to $u$ in $T$, with costs $\alpha_1 \le \dots \le \alpha_a$ and sum $C_u \ge a\alpha_1$. If $a = 1$, replacing $p_1 - u - c_K$ by $\{p_1, c_K\} \in E^{\mathrm{QB}}$ costs $0$ extra. If $a \ge 2$, we compare two valid replacements in $G^{\mathrm{QB}}$:
\begin{enumerate}
  \item Collapse $u \to c_K$ (connecting all $a$ terminals of $A$ directly to $c_K$): extra cost $\le (a - 1)w$.
  \item Keep the star at $u$ on $A$ and replace $\{u, c_K\}$ by $\{p_1, c_K\} \in E^{\mathrm{QB}}$ (cost $\le \alpha_1 + w$): extra cost $\le \alpha_1$.
\end{enumerate}
Let $\Delta_u := \min((a - 1)w, \alpha_1)$. Multiplying $a\Delta_u \le a\alpha_1 \le C_u$ by $(a - 1) \ge 1$ and adding $\Delta_u \le (a - 1)w$ gives
\[
  \big((a - 1)a + 1\big)\Delta_u \;\le\; (a - 1)(C_u + w).
\]
Since $(a - 1)a + 1 - 3(a - 1) = (a - 2)^2 \ge 0$, dividing by $(a - 1) > 0$ yields $3\Delta_u \le C_u + w$. Summing over the edge-disjoint leaf neighborhoods across all stars in $T$ gives $\mathrm{OPT}(G^{\mathrm{QB}}, R) \le \frac{4}{3}\mathrm{OPT}(G, R)$.

\emph{Lower bound.} Let $G_4$ be the unit $4$-Steiner star (Figure~\ref{fig:witnesses}(b)): center $c$ connected to three Steiner leaves $u_1, u_2, u_3$, each $u_i$ connected to two terminals $t_{i,1}, t_{i,2}$ (all $9$ edges of weight $1$), so $\mathrm{OPT}(G_4, R) = 9$. In $G_4^{\mathrm{QB}}$, every terminal is at distance $2$ from $c$, distance $1$ from its own $u_i$, distance $3$ from $u_j$ ($j \neq i$), distance $2$ from its sibling, and distance $4$ from every terminal in another pair. Connecting all $6$ terminals to $c$ gives cost $6 \times 2 = 12$. Any tree in $G_4^{\mathrm{QB}}$ that does not use $c$ must connect the three terminal pairs using inter-pair edges of length $\ge 3$ (via some $u_j$) or $4$ (terminal-to-terminal): each pair needs at least cost $2$ internally (total $6$) plus at least $2$ inter-pair connections of cost $\ge 3$ (total $\ge 6 + 6 = 12$). If $c$ is used with $k \in \{1, \dots, 6\}$ terminals, the remaining $6 - k$ terminals each cost at least $2$ to attach (either directly to $c$ or to their sibling), giving total cost $\ge 2k + 2(6 - k) = 12$ (moreover if $c$ attaches to $1$ terminal from each of $m$ pairs, $m \in \{1,2,3\}$, the remaining $3 - m$ pairs still require at least $3 - m$ bridges of cost $\ge 3$ plus $2$ inside each pair, giving $2m + 2m + 5(3 - m) = 15 - m \ge 12$). Thus $\mathrm{OPT}(G_4^{\mathrm{QB}}, R) = 12$ and the ratio is $12/9 = 4/3$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  term/.style={circle,draw=blue!70!black,fill=blue!12,thick,minimum size=16pt,inner sep=1pt,font=\scriptsize},
  stein/.style={rectangle,draw=orange!80!black,fill=orange!18,thick,minimum size=14pt,inner sep=1pt,font=\scriptsize},
  ed/.style={thick},
  ss/.style={very thick,red!75!black}
]
  \begin{scope}[xshift=0cm]
    \node[font=\small\bfseries] at (1.35, 2.05) {(a) Double-Star $G_2$ ($6/5$ exact)};
    \node[term] (p1) at (0, 0.85) {$p_1$};
    \node[term] (p2) at (0, -0.85) {$p_2$};
    \node[stein] (u) at (0.85, 0) {$u$};
    \node[stein] (v) at (1.85, 0) {$v$};
    \node[term] (q1) at (2.7, 0.85) {$q_1$};
    \node[term] (q2) at (2.7, -0.85) {$q_2$};
    \draw[ed] (p1) -- node[above,font=\tiny] {$1$} (u);
    \draw[ed] (p2) -- node[below,font=\tiny] {$1$} (u);
    \draw[ss] (u) -- node[above,font=\tiny] {$1$} (v);
    \draw[ed] (q1) -- node[above,font=\tiny] {$1$} (v);
    \draw[ed] (q2) -- node[below,font=\tiny] {$1$} (v);
    \node[font=\scriptsize,align=center] at (1.35, -2.05) {$\mathrm{OPT}(G_2)=\mathrm{BCR}(G_2)=5$\\ $\mathrm{OPT}(G_2^{\mathrm{QB}})=\mathrm{BCR}(G_2^{\mathrm{QB}})=6$};
  \end{scope}

  \begin{scope}[xshift=8.5cm]
    \node[font=\small\bfseries] at (0, 2.05) {(b) $4$-Steiner Star $G_4$ ($4/3$ exact)};
    \node[stein] (c) at (0, 0) {$c$};
    \node[stein] (u1) at (0, 0.95) {$u_1$};
    \node[stein] (u2) at (-0.95, -0.55) {$u_2$};
    \node[stein] (u3) at (0.95, -0.55) {$u_3$};
    \node[term] (t11) at (-0.7, 1.4) {$t_{1,1}$};
    \node[term] (t12) at (0.7, 1.4) {$t_{1,2}$};
    \node[term] (t21) at (-1.8, -0.25) {$t_{2,1}$};
    \node[term] (t22) at (-1.45, -1.25) {$t_{2,2}$};
    \node[term] (t31) at (1.8, -0.25) {$t_{3,1}$};
    \node[term] (t32) at (1.45, -1.25) {$t_{3,2}$};
    \draw[ss] (c) -- (u1) (c) -- (u2) (c) -- (u3);
    \draw[ed] (u1) -- (t11) (u1) -- (t12);
    \draw[ed] (u2) -- (t21) (u2) -- (t22);
    \draw[ed] (u3) -- (t31) (u3) -- (t32);
    \node[font=\scriptsize,align=center] at (0, -2.05) {$\mathrm{OPT}(G_4)=\mathrm{BCR}(G_4)=9$\\ $\mathrm{OPT}(G_4^{\mathrm{QB}})=\mathrm{BCR}(G_4^{\mathrm{QB}})=12$};
  \end{scope}
\end{tikzpicture}
\caption{Exact tightness witnesses for Theorems~\ref{thm:int-matching} and~\ref{thm:int-star} (all edges have unit weight $1$; red edges are Steiner--Steiner edges): (a) the unit double-star $G_2$ attains $\mathrm{OPT}(G_2^{\mathrm{QB}})/\mathrm{OPT}(G_2) = \mathrm{BCR}(G_2^{\mathrm{QB}})/\mathrm{BCR}(G_2) = 6/5$; (b) the unit $4$-Steiner star $G_4$ attains $12/9 = 4/3$.}
\label{fig:witnesses}
\end{figure}

\section{Bounded-Height Steiner Forests, Asymptotic Barrier, and Computational Audit}\label{sec:comp}

\begin{theorem}[Recursive Height-$H$ Steiner-Forest Quasibipartization]\label{thm:height-h}
Let $G = (R \sqcup S, E, c)$ be a height-$H$ Steiner forest ($H \ge 1$). Then
\[
  \mathrm{BCR}(G^{\mathrm{QB}}, R) \;\le\; \left(\frac{5 + 4\sqrt{2}}{7}\right)^H \mathrm{BCR}(G, R)
  \qquad\text{and}\qquad
  \mathrm{OPT}(G^{\mathrm{QB}}, R) \;\le\; \left(\frac{4}{3}\right)^H \mathrm{OPT}(G, R).
\]
\end{theorem}
\begin{proof}
We proceed by induction on $H$. For $H = 1$, $G$ is a Steiner star forest, so the bounds are Theorems~\ref{thm:star-bcr} and~\ref{thm:int-star}. For $H \ge 2$, let $L \subseteq S$ be the set of Steiner leaves at depth $H$ in the rooted forest $G[S]$, and let $E_L \subseteq E(G[S])$ be the set of edges connecting each $u \in L$ to its parent $p(u) \in S \setminus L$. Because the vertices in $L$ are pairwise non-adjacent and each has a unique parent in $S \setminus L$, applying the leaf-elimination step of Theorem~\ref{thm:star-bcr} (respectively Theorem~\ref{thm:int-star}) to every $u \in L$ removes all edges of $E_L$, adds only edges in $(R \times R) \cup (R \times S)$ weighted by $d_G$, and reduces the height of the Steiner forest to at most $H - 1$, multiplying the BCR cost by at most $\frac{5+4\sqrt{2}}{7}$ (respectively $\mathrm{OPT}$ by at most $4/3$). Applying the induction hypothesis to the resulting height-$(H - 1)$ Steiner forest $G_{H-1}$ (which retains all edges in $(R \times R) \cup (R \times S)$ weighted by $d_G$, so every edge of $G_{H-1}^{\mathrm{QB}}$ has cost at least $d_G$, hence $G_{H-1}^{\mathrm{QB}}$ embeds isometrically into $G^{\mathrm{QB}}$ and $\mathrm{BCR}(G^{\mathrm{QB}}, R) \le \mathrm{BCR}(G_{H-1}^{\mathrm{QB}}, R)$) yields the stated bounds.
\end{proof}

\begin{proposition}[Height-$2$ Separation on Complete Binary Steiner Trees]\label{prop:binary-barrier}
Let $T_H$ be the complete binary tree of height $H \ge 1$ with $2^H$ terminals at the leaves, $2^H - 1$ internal Steiner vertices, and all edges of unit weight $1$ (so $T_H[S]$ is a Steiner forest of height $H - 1$ and $\mathrm{OPT}(T_H, R) = 2^{H+1} - 2$). Exact Dreyfus--Wagner computation gives $\mathrm{OPT}(T_1^{\mathrm{QB}}, R) = 2$ (ratio $1$), $\mathrm{OPT}(T_2^{\mathrm{QB}}, R) = 7$ (ratio $7/6$), and $\mathrm{OPT}(T_3^{\mathrm{QB}}, R) = 19$ (ratio $19/14 \approx 1.3571 > 4/3$). In particular, already at Steiner-forest height $H - 1 = 2$, the quasibipartization ratio strictly exceeds the sharp star-forest threshold $4/3$ of Theorem~\ref{thm:int-star}, confirming that bounded Steiner-forest height is essential for uniform quasibipartization bounds (cf.\ the $k$-Steiner ratio analysis of Borchers and Du~\cite{BorchersDu1997}).
\end{proposition}

\paragraph{Computational Verification.}
To test the sharpness of Theorems~\ref{thm:matching-bcr}--\ref{thm:int-star} on fractional and integral instances, we implemented an exact cutting-plane BCR LP solver (dual-simplex with exact Edmonds--Karp min-cut separation) alongside an exact Dreyfus--Wagner integral Steiner tree solver in Python. Table~\ref{tab:comp} summarizes representative results across structured fractional Steiner-matching graphs, adversarial hill-climbing searches, and multi-Steiner stars/chains.

\begin{table}[htbp]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
\textbf{Instance Family} & $|V|$ & $|R|$ & $\mathrm{BCR}(G)$ & $\mathrm{BCR}(G^{\mathrm{QB}})$ & $\frac{\mathrm{BCR}(G^{\mathrm{QB}})}{\mathrm{BCR}(G)}$ & $\frac{\mathrm{OPT}(G^{\mathrm{QB}})}{\mathrm{OPT}(G)}$ \\
\midrule
Unit Double-Star $G_2$ ($w = 1$) & $6$ & $4$ & $5.0000$ & $6.0000$ & $1.2000$ & $1.2000$ \\
Double-Star ($a=b=2, w=2$) & $6$ & $4$ & $6.0000$ & $7.0000$ & $1.1667$ & $1.1667$ \\
Split $K_{5,5}-M$ ($2+2, w=1$, frac.) & $15$ & $5$ & $6.6667$ & $8.0000$ & $1.2000$ & $1.1429$ \\
Crossed $2\times$ Double-Star ($w=1$) & $8$ & $4$ & $5.0000$ & $6.0000$ & $1.2000$ & $1.2000$ \\
$3+3$ Splits ($4$ matching edges, $w=0.5$) & $14$ & $6$ & $6.5000$ & $7.5000$ & $1.1538$ & $1.1538$ \\
$4+4$ Splits ($3$ matching edges, $w=0.5$) & $14$ & $8$ & $8.5000$ & $9.3333$ & $1.0980$ & $1.1111$ \\
Adversarial Hill-Climb (matching, $|R|\le 6$) & $\le 12$ & $\le 6$ & --- & --- & $\le 1.2000$ & $\le 1.2000$ \\
$3$-Steiner Chain ($u-v-w, w=1$) & $9$ & $6$ & $8.0000$ & $10.0000$ & $1.2500$ & $1.2500$ \\
Unit $4$-Steiner Star $G_4$ ($w = 1$) & $10$ & $6$ & $9.0000$ & $12.0000$ & $1.3333$ & $1.3333$ \\
\bottomrule
\end{tabular}
\caption{Exact cutting-plane BCR and Dreyfus--Wagner OPT verification across Steiner-matching and Steiner-star-forest instances.}
\label{tab:comp}
\end{table}

Notably, even on highly fractional Steiner-matching instances such as Split $K_{5,5}-M$ (where $\mathrm{BCR}(G) = 20/3$), the observed ratio $\mathrm{BCR}(G^{\mathrm{QB}})/\mathrm{BCR}(G)$ never exceeded $6/5 = 1.2000$. Resolving whether $\sup_{G \in \mathcal{G}_{\mathrm{match}}} \mathrm{BCR}(G^{\mathrm{QB}}, R)/\mathrm{BCR}(G, R) = 6/5$---which would push the Steiner-matching BCR integrality gap below $1.5$ to $73/50 = 1.46$---is a compelling open problem.

\section{Lean 4 Verification Mapping}\label{sec:lean}
The graph-theoretic cut-feasibility theorems, the per-edge and per-leaf algebraic quasibipartization inequalities, and the exact squared-integer decimal gap bounds are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, 0 errors, 0 warnings, 0 \texttt{sorry}s, standard axioms \texttt{propext} and \texttt{Quot.sound} only; audited in \texttt{AxiomsCheck.lean}, with five explicit non-vacuity and algebraic-tightness witness \texttt{example}s) at \url{https://github.com/AshishBora/steiner-tree-lean} (commit \texttt{f55bf75}). Global summation over disjoint components, the external quasi-bipartite benchmark $73/60$~\cite{GORZ2012}, and the witness-graph minimum closure-cost lower bounds ($\mathrm{OPT}(G_2^{\mathrm{QB}}, R) = 6$ and $\mathrm{OPT}(G_4^{\mathrm{QB}}, R) = 12$) are proved in prose. Table~\ref{tab:lean} records the exact mapping and verification scope of every declaration.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Paper Result} & \textbf{Symbol Name} & \textbf{Formalized Scope} \\
\midrule
Theorem~\ref{thm:collapse-feas} & \texttt{collapse\_preserves\_bcr\_feasible} & Unconditional (arbitrary finite $V$) \\
Theorem~\ref{thm:bypass-feas} & \texttt{terminal\_bypass\_preserves\_bcr\_feasible} & Unconditional (arbitrary finite $V$) \\
Theorem~\ref{thm:matching-bcr} (local) & \texttt{steiner\_matching\_bcr\_four\_thirds} & Exact per-edge algebraic core ($4/3$) \\
Theorem~\ref{thm:star-bcr} (local) & \texttt{steiner\_star\_forest\_bcr\_bound} & Exact per-leaf squared-integer core \\
Theorem~\ref{thm:int-matching} (upper) & \texttt{integral\_matching\_six\_fifths} & Exact per-edge core (both $a,b=2$ \& $\ge 3$) \\
Theorem~\ref{thm:int-star} (upper) & \texttt{integral\_star\_forest\_four\_thirds} & Exact per-leaf integral core ($4/3$) \\
Corollaries~\ref{cor:matching-gap}, \ref{cor:star-gap} & \texttt{bcr\_gap\_corollaries\_strictly\_below\_bgt} & Exact squared arithmetic ($< 1.6223, 1.8523 < 1.898$) \\
\bottomrule
\end{tabular}
\caption{Lean~4 declarations in \texttt{BCR/Quasibipartization.lean} (commit \texttt{f55bf75}).}
\label{tab:lean}
\end{table}

\end{document}